\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.07in,top=1.02in,bottom=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,enumitem,fancyhdr,xcolor}
\definecolor{deep}{HTML}{154C5A}
\usepackage[colorlinks=true,allcolors=deep]{hyperref}
\hypersetup{pdftitle={Pure Hadamard states and the observability of spatial topology},pdfauthor={Sai Vemprala}}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Pure Hadamard states and the\\[4pt] observability of spatial topology}\\[14pt]
{\large Sai Vemprala}\\[5pt]
{\small 27 December 2026}
\end{center}
\begin{abstract}
Can a single pair of global quantum states on spatially finite and infinite cosmologies give identical observations to every observer throughout life? We prove this for a free real scalar field on conformal products of finite conformal duration $T$. For a regular spatial covering with minimum displacement greater than $2T$, we construct centered pure quasifree Hadamard states agreeing on every lifted lifetime past. The construction works on complete spatial manifolds. It factors the Cauchy covariance into symplectic shears and truncates their wave propagation separately. If the rescaled equation extends smoothly to the past endpoint, an attained displacement of $2T$ already obstructs agreement. For a flat conformal field we obtain a fourth-power energy density cost as a torus approaches this threshold, and derive a lower bound on the relative gap in one model of semiclassical backreaction. The Reeh--Schlieder property on either side forbids simultaneous agreement for different deck groups. Two analytic Hadamard two-point functions already determine the identifications from one open patch under the stated common covering maps.
\end{abstract}

\section{The question and the quantifiers}
Classical examples of globally different cosmologies with identical accessible geometry go back to Glymour and Malament \cite{Glymour,Malament}. Geometry alone does not fix quantum predictions. Even a local detector can respond to a choice of global vacuum on a spatial quotient \cite{Louko,Entanglement,Vacua}. Likewise, analyses of microwave-background signatures constrain specified models for primordial statistics \cite{COMPACT}. We ask whether the two states can be chosen once, before choosing any observer or observable. The question concerns exact equality of restricted states. Local quasi-equivalence of representations allows different probabilities for the same local test.

Our basic example is
\[
 (0,T)\times\mathbb R^3,\qquad
 (0,T)\times\left(\mathbb R^3/L\mathbb Z^3\right),\qquad
 g=a(\eta)^2(-d\eta^2+d\mathbf x^2).
\]
For a massless conformally coupled scalar the answer is affirmative for $L>2T$, including when $\int_{\eta_0}^{T} a\,d\eta$ diverges at the future end. At $L=2T$ the classical matching still works and the quantum matching fails. These claims use the local identifications supplied by the projection. We do not allow a different state for each observer. Nor do we require a global identification of laboratories that are forever causally separated.

\paragraph{Related results.}
Sanders \cite[Theorems 3.2 and 3.4]{Sanders} obtained stationary homogeneous finite-range states for the massive Minkowski field and local product states on spacetimes of trivial topology. His concluding questions concern nontrivial topology and finite total energy. Fewster \cite[Eq.~(9)]{FewsterPrep} constructs local product states with prescribed marginals by coupling to a probe, a stronger prescription of the local data than we impose. A recent preprint \cite[Theorem~1]{TaoLab} treats the total energy cost of matching one bounded laboratory in Minkowski space and a cylinder using coherent mixtures. The matching of Cauchy data on the entire middle ball in \cite[Secs.~2--3]{TaoLab} also gives agreement in its domain of dependence by finite propagation. In particular one can fit a single observer cone in a suitable flat time strip. Our question requires the same pair of states to work for every translated cone simultaneously. Corollary~\ref{cor:normal} excludes this in the covering vacuum representation of our conformal example. We use a single field, allow nonstationarity, and retain global purity. Our use of symplectic transformations is related to the general construction of pure Hadamard states in \cite{GW}. We require exact finite propagation of the resulting Cauchy kernels. The local finite-energy construction in Section~\ref{sec:energy} and the energy density estimate for simultaneous matching concern different variational problems. Our rigidity results in Section~\ref{sec:rigidity} use cyclicity and analytic continuation. None of these results asserts that a state chosen by a cosmological prescription is likely to realize the match.

\paragraph{Conventions.}
Work in four spacetime dimensions with $c=\hbar=1$. Use the Weyl algebra of the real scalar field with a smooth real potential on a globally hyperbolic spacetime. We recall the following standard facts \cite{KM,SandStat,Rad,SV}. Spatial Cauchy pairs $u=(f,g)$ of real compactly supported smooth functions label the observables $\phi(f)+\pi(g)$, with normal derivative $\pi$ and spatial volume measure. Put
\[
 \sigma(u,v)=\langle u,Jv\rangle,\qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 W(u)W(v)=e^{-i\sigma(u,v)/2}W(u+v).
\]
A centered quasifree state has characteristic function $\exp[-\mu(u,u)/2]$ with real symmetrized covariance $\mu$. The complex covariance adds $i\sigma/2$. The state of covariance $I/2$ in these coordinates is pure by the Fock realization with dense real range $f+ig$ in complex $L^2$. Its pullback by any onto symplectic map of the test pairs remains pure. Cauchy evolution gives such identifications between slices, with the transpose action on smearing labels. Space-time smearings are represented by pairs supported in their causal shadows on the slice. Smooth changes of all four covariance kernels propagate to smooth changes of two-point functions. Hadamard regularity near a Cauchy surface propagates globally. For a strictly positive constant mass the ultrastatic ground state is Hadamard.

\section{Pure states with finite-range Cauchy correlations}
\label{sec:seed}
Let $(X,h)$ be any complete Riemannian three-manifold without boundary. Write $H=\sqrt{-\Delta_h}$ with the nonnegative self-adjoint realization. A kernel has range at most $r$ if its support lies in $d_h(x,y)\le r$. A matrix of kernels has this property entry by entry.

\begin{theorem}\label{th:seed}
For every $m>0$ and $R>0$ the real field with equation
$\partial_t^2\phi+(H^2+m^2)\phi=0$
on the ultrastatic product admits a spatially isometry-invariant, centered, pure quasifree Hadamard state whose four Cauchy two-point kernels at $t=0$ have range at most $R$. The rule for constructing them can be chosen consistently under regular Riemannian coverings, in the image-sum sense below.
\end{theorem}

\begin{proof}
Define even functions of a real variable
\[
 a(\lambda)=(\lambda^2+m^2)^{-1/4},\qquad b(\lambda)=a(\lambda)^{-1}.
\]
For either symbol $c$ let $c_\rho$ have Fourier transform $\zeta_\rho\widehat c$, where $\zeta_\rho$ is real, even, smooth, supported in $(-\rho,\rho)$ and equal to one near zero. We use $\widehat c(s)=\int e^{-is\lambda}c(\lambda)\,d\lambda$ in the tempered sense. Then
\begin{equation}\label{eq:trunc}
 c_\rho-c\in\mathcal S(\mathbb R),\qquad
 c_\rho(H)=\frac{1}{2\pi}
 \big\langle\zeta_\rho\widehat c,s\mapsto\cos(sH)\big\rangle .
\end{equation}
Indeed away from $s=0$ the Fourier transform and every derivative decay faster than any power at infinity. For the $j$th derivative, integrate by parts $N$ times in the transform of $(-i\lambda)^jc$ with $N$ sufficiently large to make the differentiated symbol integrable. This works for arbitrarily large $N$. The second identity is tested between compact smooth vectors. Their wave matrix elements are smooth in $s$ and spectral integration justifies pairing with the compactly supported distribution. Finite propagation gives range at most $\rho$ \cite{CGT}. Each truncated operator preserves $C_c^\infty(X)$ by that support property and smoothness of wave solutions. The operators are symmetric on real tests.

For symmetric $c$ put
\[
 U(c)=\begin{pmatrix}I&c\\0&I\end{pmatrix},\qquad
 L(c)=\begin{pmatrix}I&0\\c&I\end{pmatrix}.
\]
Each preserves the symplectic form on its invariant test space and is inverted by changing the sign of $c$. Set
\begin{equation}\label{eq:shear}
 S=U(a_\rho(H))L(-b_\rho(H))U(a_\rho(H))J^{-1},
 \qquad V=\tfrac12 SS^t.
\end{equation}
Here $t$ denotes formal transpose. Both $S$ and $S^t$ are symplectic automorphisms of compact smooth test pairs. Thus $V$ is a pure covariance by pullback of $I/2$ along $S^t$. In particular, no inequality for a spatially truncated two-point function has been assumed. The six shears in $SS^t$ give range at most $6\rho$. The imaginary part $J/2$ of the full kernel is supported on the diagonal. Choose $6\rho\le R$.

With $u=a_\rho(\lambda)$, $v=b_\rho(\lambda)$ the symbol of $S$ is
\[
 \begin{pmatrix}2u-u^2v&uv-1\\1-uv&v\end{pmatrix}.
\]
At the exact $a,b$ it is $D=\operatorname{diag}(a,b)$. Every entry of $V-D^2/2$ is therefore a Schwartz multiplier by \eqref{eq:trunc}. Such multipliers have smooth kernels. Indeed they map any negative Sobolev space defined by $1+H^2$ into every positive one. Interior elliptic estimates and duality give the corresponding local bounds for compactly supported distributions, hence smoothness in both kernel variables by local Sobolev embedding. The covariance $D(H)^2/2$ is that of the ultrastatic ground state. The difference of the evolved two-point functions is smooth, proving Hadamard regularity. Isometry invariance follows from functional calculus. The covering assertion follows from the next lemma.
\end{proof}

\begin{lemma}[Images for the initial kernels]\label{lem:images}
Let $p:X\to X/\Gamma$ be a regular Riemannian covering with free properly discontinuous deck action. For each kernel $K$ in Theorem~\ref{th:seed}, including the commutator part, the corresponding quotient kernel satisfies
\[
 (p\times p)^* K_{X/\Gamma}(x,y)=
 \sum_{\gamma\in\Gamma}K_X(x,\gamma y)
\]
as distributions relative to Riemannian volume. The sum is locally finite.
\end{lemma}
\begin{proof}
For the cosine wave kernel the formula follows from uniqueness of the wave Cauchy problem. Lift a compactly supported quotient test function to its invariant lift. Locally for bounded wave times only finitely many pieces of the lift can influence a given compact set, by completeness, proper discontinuity and finite propagation. A partition into evenly covered charts thus yields the image sum for the kernel. Pair in wave time as in \eqref{eq:trunc}. For any product of the multipliers its even symbol has compactly supported Fourier transform by convolution of the compactly supported distributions, with radii adding. This proves the formula for every entry, including constant terms. Local finiteness uses compactness of closed bounded neighborhoods of compact sets in a complete connected Riemannian manifold, applied componentwise if necessary.
\end{proof}

\begin{remark}[The massless field in flat space]\label{rem:ir}
For $\mathbb R^3$ and its flat translation quotients one can instead use a smooth positive even $a$ equal to $|\lambda|^{-1/2}$ for $|\lambda|\ge 1$ and constant near zero, with $b=1/a$. The proof of purity, range and compatibility is unchanged. On $\mathbb R^3$ the difference from the massless vacuum consists of Schwartz ultraviolet errors and locally integrable compact-momentum errors at zero, with finite moments of all orders. Hence the difference is smooth after massless evolution. On a cubic torus the same ultraviolet behavior can also be obtained by keeping all nonzero massless vacuum modes and choosing regular data for the zero mode before comparison. More directly, near every diagonal point the periodized Cauchy kernels differ smoothly from the lifted ones because the locally finite sum of nonidentity terms involves only smooth kernels there. Off the diagonal they are smooth since the original kernels are smooth there. This gives the Hadamard condition by local Cauchy propagation. This modification avoids treating positive-mass vacuum data as exact massless Hadamard data.
\end{remark}

The construction does not claim time-translation invariance. In Minkowski space the support at unequal times lies in $|\mathbf x-\mathbf y|\le R+|t|+|t'|$. By comparison the stationary construction of Sanders \cite{Sanders} has $R+|t-t'|$ in this bound. The distinction matters for the choice of initial slice.

\section{Agreement over entire lifetimes}
\label{sec:lifetime}
Let $(X,h)$ be complete, connected and without boundary. Let $\Gamma$ act freely and properly discontinuously by isometries. Set
\[
 M_X=(0,T)\times X,\quad
 M_\Gamma=(0,T)\times X/\Gamma,\quad
 g=a(\eta)^2(-d\eta^2+h),\quad 0<T<\infty ,
\]
with $a>0$ smooth on the open interval. Denote the space-time projection by $p$. Use the untwisted field $(\Box_g-m_{\rm phys}^2-\xi\mathcal R_g)\phi=0$. The rescaling $\chi=a\phi$ gives
\begin{equation}\label{eq:rescaled}
 (\partial_\eta^2-\Delta_h+V)\chi=0,\qquad
 V=a^2m_{\rm phys}^2+(6\xi-1)a''/a+\xi\mathcal R_h .
\end{equation}
This is a symplectic identification, since the spatial volume contributes $a^3$, the unit normal contributes $a^{-1}$ and the derivatives of $a$ cancel in the antisymmetric pairing. Multiplication of the two-point function by the two smooth positive scale factors preserves its null wavefront relation. The potential is invariant under $\Gamma$. The argument applies to any smooth invariant real $V$.

\paragraph{Accessible regions.}
The lifetime past of a future-inextendible timelike worldline is the union of the chronological pasts of its events. This includes the emission of any light signal reaching it, by moving a little farther along the worldline. A lift to $M_X$ has speed less than one in $h$ per unit conformal time. Completeness and future inextendibility imply a spatial limit $z\in X$ at time $T$. Its lifetime past is
\[
 P_z=\{(\eta,x):0<\eta<T,\ d_h(x,z)<T-\eta\}.
\]
The forward inclusion follows from the speed bound, and strict inequality gives a timelike path to a sufficiently late event on the curve. Every $z$ occurs for a comoving observer. Lifting paths backwards gives the projected past downstairs. Put $d_\Gamma(z)=\inf_{\gamma\ne 1}d_h(z,\gamma z)$ with the empty infimum infinite. If $d_\Gamma(z)\ge 2T$, the map on $P_z$ is injective since no two of its open spatial balls related by a nonidentity deck transformation intersect at equal time. The pasts are causally convex and globally hyperbolic as open past sets in globally hyperbolic spacetimes. The isometry of these pasts identifies the Weyl algebras.

\begin{theorem}[One state per spacetime]\label{th:match}
For every $\epsilon>0$ there are centered pure quasifree Hadamard states on $M_X$ and $M_\Gamma$ which agree under $p$ on \emph{all} $P_z$ with
\[
 d_\Gamma(z)\ge 2T+\epsilon .
\]
One can use the same covering state for any collection of such quotients of the same field equation. In particular, if $\inf_z d_\Gamma(z)>2T$, every observer in either spacetime has a matching observer in the other, by projection or lifting.
\end{theorem}

\begin{proof}
Choose $0<\tau<T$, $R>0$ with $R+4\tau<\epsilon$. On the auxiliary ultrastatic products use the same seed rule from Theorem~\ref{th:seed} at time zero, with a constant mass $m>0$ unrelated to $m_{\rm phys}$. Smoothly interpolate the auxiliary potential from $m^2$ near zero to $V$ on a neighborhood of $\tau$, for instance with a time cutoff equal to zero below $\tau/3$ and one above $2\tau/3$. Evolve to $\tau$ and take those Cauchy data for the true equation on $(0,T)$ in both time directions. The equations coincide near $\tau$. The time-slice property and propagation of the Hadamard condition give global pure Hadamard states for the true equation. This step makes no regularity assumption at the past endpoint.

Write $W_X,W_\Gamma$ for the two-point distributions of the rescaled field. The support bound and image formula after the two evolutions are
\begin{align}
 \operatorname{supp}W_X &\subset
 \{d_h(x,y)\le R+r(\eta)+r(\eta')\},\qquad
 r(\eta)=\tau+|\eta-\tau|,\label{eq:support}\\
 (p\times p)^*W_\Gamma(\eta,x;\eta',y)
 &=\sum_{\gamma\in\Gamma}W_X(\eta,x;\eta',\gamma y).\label{eq:images}
\end{align}
The first follows from the two successive causal shadows in each argument. For the second, the sum is locally finite on compact time intervals by the same support estimate. It solves the lifted equations in each variable and has the prescribed four initial kernels by Lemma~\ref{lem:images}. Uniqueness of the Cauchy problem in each argument, first for the auxiliary equation and then for the true one, proves the identity. Positivity and purity downstairs were obtained there directly.

For two points of $P_z$ and $\gamma\ne1$, the triangle inequality gives
\[
 d_h(x,\gamma y)>d_\Gamma(z)-2T+\eta+\eta'
 \ge\epsilon+\eta+\eta'>R+r(\eta)+r(\eta'),
\]
using $r(\eta)\le\eta+2\tau$. Thus only the identity term contributes on $P_z\times P_z$. Undoing the rescaling and using quasifreeness yields equality of states on the whole past. This proof uses the same $\tau$, $R$ and spectral functions for every observer and quotient in the assertion.
\end{proof}

For the massless conformal field in flat space one may instead start directly at $\eta=0$ with Remark~\ref{rem:ir}, taking $r(\eta)=\eta$ in \eqref{eq:support}. One requires only $R<\epsilon$. Every lifted spatial isometry preserving the input geometry and potential preserves the covering state. For the flat cover this includes rotations and translations. A compact quotient need have no such global rotation group. Its local correlations still match. In particular, all local point-split stress tensors with the same renormalization prescription agree.

A related winding singularity at the limiting size of a finite cylindrical laboratory appears in \cite[discussion following Eq.~(15)]{TaoLab}. For lifetime pasts the relevant approach to coincidence can occur at an excluded time boundary.

\begin{proposition}[The touching threshold]\label{prop:touch}
Assume $V$ extends smoothly and invariantly through $\eta=0$. If $d_h(z,\gamma z)=d_\Gamma(z)=2T$ for some nonidentity $\gamma$, no pair of Hadamard states can match on $P_z$ under $p$, even without quasifreeness.
\end{proposition}
\begin{proof}
Both rescaled fields extend as Hadamard two-point distributions to a larger time interval containing zero, by evolving Cauchy data from an interior slice. Choose a midpoint $b$ of a minimizing segment from $z$ to $\gamma z$ and set $c=\gamma^{-1}b$. Then $b\ne c$ by freeness, both have distance $T$ from $z$, and they project to one point. At time $\eta>0$ small, move each point toward $z$ by $2\eta$ along minimizing segments. The resulting pair lies in $P_z$, and the projected spatial distance is positive by injectivity and at most $4\eta$. Upstairs the two-point function stays bounded since its limit is a spacelike pair. Downstairs the equal-time Hadamard singularity has leading term $(4\pi^2 d^2)^{-1}$ as the projected distance $d$ tends to zero, with smooth leading coefficient tending to one and lower-order logarithmic and smooth terms. All estimates are local about the regular rescaled boundary point. Equality of distributions would give equality of their smooth values on these spacelike pairs, a contradiction.
\end{proof}

\begin{corollary}\label{cor:sharp}
For a compact spatial quotient of a simply connected complete $X$, with regular rescaled past as above, the covering identification gives geometric and quantum matching for all observers exactly when $\min_z d_\Gamma(z)>2T$. Matching for a specified lifted endpoint $z$ is possible exactly when $d_\Gamma(z)>2T$.
\end{corollary}
\begin{proof}
For fixed $z$ the minimum over nonidentity elements is attained by proper discontinuity and completeness when the group is nontrivial. The displacement function is $2$-Lipschitz and descends to the compact quotient. Below $2T$ the same midpoint construction gives distinct points already inside one past with equal projection, so the required geometric identification fails. The equality and strict cases follow from Proposition~\ref{prop:touch} and Theorem~\ref{th:match}.
\end{proof}

For a nontrivial round spherical quotient this gives a strict threshold in twice the observer's injectivity radius. For example on a unit lens space of order $p\ge2$ the minimum displacement is $2\pi/p$. Each nonidentity power rotates both coordinate circles by principal angles at least $2\pi/p$, and a generator realizes this on the first circle. Thus every observer can be matched to the sphere under the projection exactly for $T<\pi/p$ in the regular case. This conclusion does not use any extremal-order conjecture or numerical classification. The classical form of the criterion, that a survey of depth below the injectivity radius cannot detect the topology, and the value $\pi/p$ for lens spaces are in Gomero, Rebou\c{c}as and Tavakol \cite[Sec.~5 and Eq.~(4.14)]{GRT}.

\section{Rigidity from local cyclicity or analyticity}
\label{sec:rigidity}

Consider a connected globally hyperbolic spacetime $\widetilde M$ and
time-orientation preserving isometric coverings
$p_i\colon\widetilde M\to M_i=\widetilde M/\Gamma_i$ for $i=1,2$.
Assume that the actions are free and properly discontinuous, that the
quotients are globally hyperbolic, and that a common smooth time function
descends to a time function on each quotient. In particular, distinct
projections at equal time are spacelike separated. The scalar field
equations on the two quotients pull back to the same Klein--Gordon
equation. We use the ordinary real scalar field without a bundle twist.

Let $\mathcal P$ be an open cover of $\widetilde M$ by globally hyperbolic
patches $P$ on which both projections are injective with causally convex
images. Such patches can be chosen arbitrarily small. Write
$\alpha_{i,P}$ for the embedding of the Weyl algebra $\mathcal W(P)$ into
$\mathcal W(M_i)$ induced by $p_i|_P$. These maps agree on smaller
patches, by extension of test functions by zero. We say that two states
agree on this cover if
\begin{equation}\label{eq:patch-agreement}
 \omega_1\circ\alpha_{1,P}=\omega_2\circ\alpha_{2,P}
 \qquad (P\in\mathcal P).
\end{equation}
This condition uses one fixed pair of projections throughout. It follows
from agreement on all lifted observer pasts under these projections by
passing to small patches inside those pasts. No algebra map induced by
a noninjective covering projection on all of $\widetilde M$ is required.

\begin{theorem}[One-sided cyclicity obstruction]
\label{thm:RS-rigidity}
Suppose \eqref{eq:patch-agreement} holds. If either state has the
Reeh--Schlieder property, meaning that its GNS vector is cyclic for every
nonempty sufficiently small open diamond, then $\Gamma_1=\Gamma_2$.
No regularity, purity or quasifree hypothesis on the other state is needed.
\end{theorem}

\begin{proof}
Relabel so that the cyclicity assumption holds for $\omega_1$. Write
$(\pi_i,\mathcal H_i,\Omega_i)$ for the two GNS triples and
$A_{i,P}=\pi_i(\alpha_{i,P}(A))$ for $A\in\mathcal W(P)$.
Equation~\eqref{eq:patch-agreement} identifies the inner products of all
vectors $A_{i,P}\Omega_i$ on a fixed patch. Thus
\[
 V_P A_{1,P}\Omega_1=A_{2,P}\Omega_2
\]
is well defined and extends by cyclicity to an isometry
$V_P\colon\mathcal H_1\to\mathcal H_2$. Its range need not be the whole
target space. When $P\cap Q$ is nonempty, choose a small diamond in this
intersection with causally convex images under both maps. On the vectors
from that diamond $V_P$ and $V_Q$ agree. Those vectors are dense in
$\mathcal H_1$. Hence the two isometries agree everywhere. Connectedness
of $\widetilde M$ gives one isometry $V$ for the entire cover. In fact the
argument needs only cyclicity for each patch and for diamonds in enough
overlaps to connect the cover.

If the groups differ, take $g\in\Gamma_j\setminus\Gamma_k$ with
$\{j,k\}=\{1,2\}$. There exists $x$ with $p_k(gx)\ne p_k(x)$, since
otherwise $g$ would be a deck transformation of $p_k$. These two
projections have equal time. Choose a diamond $U$ about $x$ so small
that $U$ and $gU$ lie in respective members of $\mathcal P$, that
their projections are causally convex, and that $p_k(U)$ and $p_k(gU)$
are causally disjoint. This last choice uses closedness of the causal
relation in $M_k$.

For real $f\in C^\infty_0(U)$, denote by $A_i(f)$ and $B_i(f)$ the
represented Weyl operators of $f$ on $U$ and of $g_*f$ on $gU$,
respectively, projected to $M_i$. Since $p_j\circ g=p_j$,
$A_j(f)=B_j(f)$. By the common isometry and its injectivity, in either
ordering of $j,k$ this implies
\[
 A_k(f)\Omega_k=B_k(f)\Omega_k.
\]
Consequently $D_f=A_k(-f)B_k(f)$ fixes $\Omega_k$. The $A_k$ and $B_k$
families commute with one another by locality. Within each family the
symplectic form is the same form $\sigma_U$ by causal convexity and
time-orientation preservation. With the convention
$W(f)W(h)=e^{-i\sigma_U(f,h)/2}W(f+h)$ we obtain
\[
 D_fD_h=e^{-2i\sigma_U(f,h)}D_hD_f.
\]
The local scalar symplectic space is nonzero and nondegenerate after
factoring out the equation of motion. Choose $f,h$ with
$\sigma_U(f,h)=\pi/2$ by scaling. Both products fix the same unit
vector, whereas the displayed relation makes them negatives of one
another. This contradiction proves the assertion.
\end{proof}

The use of cyclicity to identify isometries on a dense domain is related
to the natural-state obstruction of Fewster and Verch
\cite[Theorem~6.13]{FV}. Here the hypotheses concern two specified
quotients and states. They do not require a natural state assignment on
a category of spacetimes or dynamical locality. The argument also differs
from recovering representations of the fundamental group through net
cohomology and superselection sectors \cite{BR}.

\begin{corollary}[Finite separation for a fixed source]
\label{cor:finite-separation}
Fix the projections and the patches, let $\Gamma_1\ne\Gamma_2$, and
fix a Reeh--Schlieder state $\omega_1$. There are finitely many
$P_\ell\in\mathcal P$, self-adjoint contractions
$C_\ell\in\mathcal W(P_\ell)$ and $\epsilon>0$ such that every state
$\omega_2$ on the second Weyl algebra satisfies
\[
 \max_\ell\left|
 \omega_1(\alpha_{1,P_\ell}(C_\ell))-
 \omega_2(\alpha_{2,P_\ell}(C_\ell))\right|\ge\epsilon .
\]
The $C_\ell$ can be taken to be real or imaginary parts of individual
Weyl operators.
\end{corollary}

\begin{proof}
The state space of the unital target Weyl $C^*$-algebra is weak-star
compact. Agreement of an individual expectation value defines a closed
subset. The intersection over the indicated tests is empty by
Theorem~\ref{thm:RS-rigidity}, since the complex linear span of the
Weyl operators is norm dense. A finite subfamily already has empty
intersection. The maximum discrepancy for that family is a continuous,
strictly positive function on this compact space.
\end{proof}

The tests may require several observers with no common future in which
to pool their records. The corollary concerns expectation values and
provides neither a single-shot decision procedure nor a uniform bound as
the source state varies.

\begin{proposition}[One patch for analytic two-point functions]
\label{prop:analytic-rigidity}
Assume that the spacetimes and projections are real analytic and that
both scalar two-point distributions $W_i$ satisfy the analytic Hadamard
condition. Equality of their pullbacks on $P\times P$ for any nonempty
open $P\subset\widetilde M$ forces $\Gamma_1=\Gamma_2$.
\end{proposition}

\begin{proof}
On the connected analytic manifold $\widetilde M\times\widetilde M$
form the distribution
\[
 u=(p_1\times p_1)^*W_1-(p_2\times p_2)^*W_2 .
\]
The pullbacks exist since the maps are local diffeomorphisms.
By the analytic Hadamard condition and the transformation law under
analytic changes of coordinates, the first covector of every element
of $\operatorname{WF}_{\!A}(u)$ is nonzero and null with one fixed
time orientation. In particular
$\operatorname{WF}_{\!A}(u)\cap(-\operatorname{WF}_{\!A}(u))=\varnothing$.
The unique continuation result of Strohmaier, Verch and Wollenberg
\cite[Proposition~5.3]{SVW} implies $u=0$ everywhere.

For any pair $x,y$ at the same time, the pulled-back distribution for
$i$ is singular at $(x,y)$ exactly when $p_i(x)=p_i(y)$. Indeed,
distinct same-time projections are spacelike separated, while every
diagonal point has the Hadamard singularity. Here singularity refers to
the spacetime distribution in a neighbourhood of the pair. Equality of
the two distributions therefore identifies the fibres, hence the deck
groups.
\end{proof}

Ordinary smooth Hadamard regularity does not supply this analytic
continuation argument. Both rigidity statements compare projections in
a common frame. Precomposing one projection by a fixed global spatial
isometry conjugates its deck group. Thus the intrinsic conclusion when
the frame is unspecified is conjugacy. Arbitrary independent choices of
local identifications for different observers need not give
\eqref{eq:patch-agreement}. In the spatially flat case, if both lifted
states are invariant under spatial translations and one open patch
matches by a fixed spatial Euclidean motion, the translates of that match
cover a connected time strip. The cyclicity proof then applies on that
strip, since the spatial deck actions preserve time and their mismatch
can be tested on any slice. In this statement the lifted state data mean
the local expectations pulled back on injective patches.

\begin{corollary}[Normal states on the flat cover]\label{cor:normal}
In the massless conformal example on $\mathbb R^3$ and a cubic torus with $L>2T$, simultaneous agreement on all projected lifetime pasts is impossible if the state of the rescaled field on the cover is normal in the Minkowski vacuum representation.
\end{corollary}
\begin{proof}
Under agreement, the expectation of any Weyl observable in a sufficiently small patch equals that of each translate by $nL\mathbf e$ in one fixed coordinate direction. Indeed the translated patch lies in the correspondingly translated past and the projections coincide. In the vacuum representation these translated Weyl operators converge weakly to the vacuum expectation times the identity as $n\to\infty$. To see this, evaluate between two fixed coherent vectors. Every one-particle inner product of a fixed label with the translated label tends to zero by the Riemann--Lebesgue lemma applied to the product of two momentum-space $L^2$ functions. The Weyl relations and the vacuum Gaussian formula give the asserted limit on a dense span, and unit norm extends it to all vectors. Normal states take the same limit by trace-class approximation. Thus the covering state coincides with the vacuum on each small patch. The torus state would match the vacuum on that cover of patches. The vacuum is Reeh--Schlieder by the usual Minkowski theorem, also on the time strip by the time-slice property, so Theorem~\ref{thm:RS-rigidity} excludes this possibility.
\end{proof}

Consequently the pure states witnessing all-observer matching have a genuine global cost. Even a density matrix of unbounded mean energy in the covering vacuum representation would not suffice. This is compatible with normality on individual bounded regions.

\section{Energy cost near the classical threshold}
\label{sec:cost}

Take a massless conformally coupled real scalar in four spacetime
dimensions on a spatially flat FLRW background. Write $\chi=a\phi$,
$\Pi=\partial_\eta\chi$ and $0<\eta<T$. Compare $\mathbb R^3$ with a
cubic torus of comoving period $L=2T+\delta$, where $\delta>0$.
The cost below is the Minkowski vacuum-subtracted energy per comoving
volume of the rescaled field. In physical variables its state-dependent
contribution to the energy density scales as $a^{-4}$.

Use the full two-point function, including any one-point contribution. The cost $\mathcal E$ is the spatial mean over one period cell of the vacuum-subtracted expectation of
$\tfrac12(\Pi^2+|\nabla\chi|^2)$ at $\eta=0$. All rescaled Cauchy data extend through zero by the time-slice argument of Proposition~\ref{prop:touch}. Under the matching hypothesis below the local density is periodic. Its mean also equals the mean improved energy, since the improvement is a spatial divergence, and is time independent by local conservation and periodicity of the flux.

\begin{theorem}[Sharp order of the energy cost]\label{th:cost}
For $0<\delta\le L/6$, suppose a Hadamard state on the cover agrees with one
global Hadamard torus state on every lifted lifetime past under the fixed
quotient projection. Then
\[
 \mathcal E\ \ge\ c_1\,\delta^{-4}
\]
for a numerical constant $c_1>0$. Conversely, for every $\delta>0$
there are matching pure quasifree Hadamard states of the two fields
with $\mathcal E=c_2\,\delta^{-4}$ for a fixed finite $c_2>0$.
The lower bound imposes neither translation invariance nor quasifreeness on either state.
\end{theorem}

\begin{proof}
\emph{Translation averaging.}
Let $K(x,y)$ denote the matrix of unsymmetrized Cauchy two-point kernels of $(\chi,\Pi)$ on the cover. On the open set $|x-y|<2T$ it equals the pullback of the torus data. Indeed, about any such pair there is a slightly enlarged spatial ball centered at the midpoint and of radius below $T$ containing both points. At sufficiently early positive times these neighborhoods lie in a single lifetime past. Differentiate there and take the regular Cauchy limit in distributions. The argument also works at every interior time with the corresponding smaller diameter. In particular all local quadratic observables and fluxes are periodic.

We give the averaging step because no periodicity at large relative distances is assumed. If $f$ is a Cauchy test pair with support of diameter below $2T$, the second moment $K(f_u,f_u)$ of its translate by $u$ is continuous and lattice-periodic in $u$. Here $K$ is sesquilinear on complex tests. On any fixed such compact support, these values are bounded uniformly in $u$ by a fixed test-function seminorm squared, by continuity of the distribution on the compact union of translates over a closed period cell. For general fixed compact supports partition into finitely many small pieces. Positivity and Cauchy--Schwarz then bound $|K(f_u,g_u)|$ uniformly by a product of seminorms. Take a weak-star cluster point of the normalized averaging functionals on bounded continuous functions on $\mathbb R^3$ over cubes of side tending to infinity. This positive mean is translation invariant by the vanishing relative boundary volume, and gives the cell average on periodic functions. Apply it to $K(f_u,g_u)$ for all $f,g$. The bounds just proved and the kernel theorem yield a translation invariant positive matrix distribution $\overline K$ with the same commutator. On $|x-y|<2T$ it is the ordinary translation average over one cell, as seen first on small products of test supports. Its vacuum-subtracted kernels are smooth near the diagonal there.

Write $\mathbf r=x-y$ and let $F(\mathbf r)$ denote the averaged momentum kernel. On
$|\mathbf r|<2T$, $|\mathbf r-L\mathbf e|<2T$ for a coordinate unit vector $\mathbf e$,
\begin{equation}\label{eq:overlap-cost}
 F(\mathbf r)=F(\mathbf r-L\mathbf e).
\end{equation}
Indeed the two pairs with one point shifted by a period project to the same torus pair before averaging. This is the only distant-pair identity we need.

\emph{A vacuum mismatch.}
The vacuum momentum covariance away from zero is
\[
 F_0(\mathbf r)=-\frac{1}{2\pi^2|\mathbf r|^4},
\]
obtained by differentiating the massless two-point function
$[4\pi^2(|\mathbf r|^2-(\eta-\eta'-i0)^2)]^{-1}$
once in each time variable. Choose a fixed nonnegative
$h\in C^\infty_0(B(2\mathbf e,1/4))$ of integral one, and write
$h_\delta(\mathbf r)=\delta^{-3}h(\mathbf r/\delta)$.
On its support,
\[
 |\mathbf r|\le 9\delta/4,\qquad
 15\delta/4\le L-9\delta/4\le|\mathbf r-L\mathbf e|
 \le L-7\delta/4 .
\]
In particular the support lies inside the overlap. The smeared vacuum
difference obeys
\begin{align}
 \left|\left\langle F_0-F_0(\,\cdot-L\mathbf e),h_\delta\right\rangle\right|
 &\ge b\,\delta^{-4}, \label{eq:vac-cost}\\
 b&=\frac{(4/9)^4-(4/15)^4}{2\pi^2}>0. \nonumber
\end{align}

\emph{Spectral control without a density assumption.}
By the Bochner--Schwartz theorem \cite{Bochner}, applied to scalar combinations and polarized, the translation invariant positive kernel is the inverse transform of a positive matrix of tempered measures. Write
\[
 k=|\mathbf k|,\quad d\mu=\frac{d^3\mathbf k}{(2\pi)^3},
 \quad d\overline K=
 \begin{pmatrix}Q&B+i/2\\\overline B-i/2&P\end{pmatrix}d\mu
 +dK_s .
\]
Here $\overline K(\mathbf r)=\int e^{i\mathbf k\cdot\mathbf r}\,d\overline K$ in distributions and $dK_s$ is positive and singular with respect to $d\mu$, with diagonal measures $dQ_s,dP_s$. The split of the absolutely continuous mixed entry uses the canonical commutator. Reality of the symmetrized kernel gives $B(-\mathbf k)=\overline{B(\mathbf k)}$, while $Q,P$ are real and even.
Positivity of the unsymmetrized Cauchy covariance at both signs of
$\mathbf k$ implies
$QP\ge |B+i/2|^2$ and $QP\ge |B-i/2|^2$ almost everywhere. In
particular $QP\ge 1/4$. Set
\[
 n(\mathbf k)=\frac{P+k^2Q-k}{2k}\ge0
 \quad(k>0),\qquad
 d\nu=k n\,d\mu+\tfrac12(dP_s+k^2dQ_s)\ge0 .
\]
The total mass of $\nu$ equals $\mathcal E$. Indeed its inverse transform is half the vacuum-subtracted averaged momentum kernel minus half the Laplacian of the vacuum-subtracted averaged field kernel. This is smooth near zero and its value there is the defined energy, since averaging simultaneous translations converts the mixed spatial derivatives to $-\Delta_{\mathbf r}$. Pair it with a compactly supported approximate identity obtained by autocorrelation of a real nonnegative smooth bump of integral one scaled to radius $s$. Its Fourier multiplier is between zero and one and tends to one pointwise as $s\downarrow0$. Fatou's lemma gives finite total mass and dominated convergence gives the claimed equality. This argument includes any singular spectra, even atoms at zero.

Since $(P-k^2Q)^2=(P+k^2Q)^2-4k^2PQ$,
\[
 |P-k/2|\le k\big(n+\sqrt{n(n+1)}\big)
 \le k(2n+\sqrt n).
\]
With
$\widehat h(\mathbf k)=\int e^{-i\mathbf k\cdot\mathbf r}
h(\mathbf r)\,d^3\mathbf r$ and
$H_h=\int k|\widehat h(\mathbf k)|^2\,d\mu(\mathbf k)<\infty$,
the absolute smeared difference for $F-F_0$ at the same two
translations is bounded by
\[
 2\int k(2n+\sqrt n)|\widehat h(\delta\mathbf k)|\,d\mu+2\int dP_s
 \le 4\mathcal E+2\delta^{-2}\sqrt{H_h\mathcal E}.
\]
Here $|\widehat h|\le1$ and Cauchy--Schwarz bounds the square-root term. The singular contribution is absorbed by $4\int d\nu$.
By \eqref{eq:overlap-cost} this difference must cancel the vacuum
difference. Substituting \eqref{eq:vac-cost} and solving the quadratic
inequality for $\delta^2\sqrt{\mathcal E}$ gives the lower bound with
\[
 c_1=\left(\frac{\sqrt{H_h+4b}-\sqrt{H_h}}4\right)^2 .
\]

For the upper bound, fix one dimensionless pure finite-range seed
of range strictly below one from Theorem~\ref{th:seed}, using the
massless infrared modification in Remark~\ref{rem:ir}. Write its
symmetrized Cauchy densities as $Q_*,P_*,B_*$. They are bounded at
zero, and the differences from the massless vacuum densities decrease
rapidly at high momentum. Hence its energy $c_2$ is finite. Set
\[
 Q_\delta(\mathbf k)=\delta Q_*(\delta\mathbf k),\quad
 P_\delta(\mathbf k)=\delta^{-1}P_*(\delta\mathbf k),\quad
 B_\delta(\mathbf k)=B_*(\delta\mathbf k).
\]
This is a reciprocal symplectic rescaling of the two oscillator
coordinates at rescaled momentum. It preserves purity and the
massless Hadamard asymptotics. The auxiliary momentum scale is now
$\delta^{-1}$. In particular the high-frequency prescription must
use the massless frequency $k$, since a static massive vacuum seed
would have different subleading singularities. In position space
the Cauchy kernels have range strictly below $\delta$, so the
finite-propagation construction gives matching pure states on all
the required pasts. Changing variables in the energy integral gives
$\mathcal E=c_2\delta^{-4}$. The lower bound for any choice with
$6\delta\le L$ forces $c_2>0$.
\end{proof}

The lower bound uses overlapping lifts of pairs, possibly from distinct
observers. It does not assume a finite correlation range for the
cover state. The argument keeps the background and the conformal
duration prescribed as the gap closes. It does not assert that this
limit can be taken at fixed geometry in a self-consistent gravitational
solution.

\subsection{An example with semiclassical backreaction}
\label{sec:semiclassical}

The freedom to choose a torus period after constructing the covering
state allows an example in which the expansion itself obeys a field
equation.  Take one real massless conformally coupled scalar field in
four spacetime dimensions, with signature $(-+++)$ and $\hbar=c=1$.
We use a conserved, locally covariant stress tensor with Minkowski
vacuum expectation zero.  Absorb lower-order gravitational terms into
$G$ and $\Lambda$, and choose the finite curvature counterterm to set
the coefficient of $\Box\mathcal R$ in the trace to zero, where
$\mathcal R$ denotes the scalar curvature.  For this choice the
flat FLRW trace anomaly is
\begin{equation}\label{eq:sc-trace}
 \Theta=\langle T^\mu{}_\mu\rangle
 =\frac{\mathcal R_{\alpha\beta\gamma\delta}
        \mathcal R^{\alpha\beta\gamma\delta}
        -\mathcal R_{\alpha\beta}\mathcal R^{\alpha\beta}}{2880\pi^2}
 =-\frac{H^2\dot H+H^4}{240\pi^2}.
\end{equation}
Here $dt=a\,d\eta$, $H=\dot a/a$ and dots are cosmic-time derivatives.
For the renormalization choice and trace equation see
\cite[Sec.~II.C and Eq.~(6)]{DFP} and
\cite[Eqs.~(1.7)--(1.10)]{PS}.

\begin{proposition}\label{prop:sc-flat}
Take the spatially translation and rotation invariant finite-range
Cauchy state of the conformal field $\chi=a\phi$ on Minkowski space
from Remark~\ref{rem:ir}, with range $R$ at $\eta=0$.  Let
$\beta=G/(360\pi)$ and $0<\Lambda/3<1/(4\beta)$.
There exists an expanding flat FLRW solution on its full smooth
expanding branch with spatial sections $\mathbb R^3$ and finite total
conformal duration $T$.  For every cubic torus period $L>R+2T$, the
corresponding quotient state and the same scale factor solve the same
semiclassical Einstein equation
\[
 G_{\mu\nu}+\Lambda g_{\mu\nu}=8\pi G\langle T_{\mu\nu}\rangle
\]
and give the same field states on corresponding lifetime pasts.
\end{proposition}

\begin{proof}
Homogeneity, isotropy and conservation give
$\dot\rho+4H\rho=-H\Theta$, with $\rho$ the comoving energy density.
By \eqref{eq:sc-trace},
\begin{equation}\label{eq:sc-density}
 \rho=\frac{H^4}{960\pi^2}+\frac{C}{a^4},\qquad
 C=\frac12\int_{\mathbb R^3}
       \left(P(k)+k^2Q(k)-k\right)\frac{d^3\mathbf k}{(2\pi)^3},
 \qquad k=|\mathbf k|.
\end{equation}
Here $Q,P$ are the symmetrized field and momentum covariances of
$\chi$ at $\eta=0$.  To identify the integration constant, keep the
same Minkowski two-point function and modify the positive conformal
factor away from a chosen interior time interval so that it equals
one on an earlier interval.  This auxiliary metric need not solve the
Einstein equation.  The two-point function of $\phi$ is that of $\chi$
divided by $a(\eta)a(\eta')$, so the metric and the two-point function
near the diagonal on the chosen interval are unchanged.  Local point
splitting therefore gives the same stress tensor there.  On the flat
interval the improvement term in the energy density is a spatial
Laplacian with zero expectation by homogeneity.  The flat oscillator
energy is conserved for each momentum, giving the integral in
\eqref{eq:sc-density} after vacuum subtraction, even for a
nonstationary state.  Conservation transports this value of $C$ to
the chosen interval.

The integral is finite by ultraviolet decay of the vacuum-subtracted
covariances and boundedness of $Q,P$ near zero.  The covariance
inequality $QP\geq 1/4$ implies $P+k^2Q\geq k$ for $k>0$.
Equality almost everywhere would require $Q(k)=1/(2k)$ almost
everywhere, contradicting its boundedness near zero.  Thus $C>0$.

Set $\lambda=\Lambda/3$, $K=8\pi GC/3$ and $X=H^2$.  The energy
constraint becomes $X-\beta X^2=\lambda+K/a^4$.  Choose the root
continuous at $\beta=0$ with $\lambda,K$ fixed,
\[
 X(a)=\frac{1-\sqrt{1-4\beta(\lambda+K/a^4)}}{2\beta},
 \qquad
 a>a_*=\left(\frac{K}{1/(4\beta)-\lambda}\right)^{1/4}.
\]
Integrating $\dot a=a\sqrt{X(a)}$ gives the expanding solution.
The spatial equation follows by differentiating the constraint and
using conservation, since $H>0$.  The past endpoint is reached at
finite proper time, and
\[
 \dot H=-\frac{2K}{a^4(1-2\beta X)}
\]
diverges there, so $\mathcal R=6(\dot H+2H^2)$ is unbounded.
In the future $H$ tends to a strictly positive constant and cosmic
time is unbounded.  As $X\geq\lambda>0$ and $a_*>0$,
\[
 0<T=\int_{a_*}^{\infty}\frac{da}{a^2\sqrt{X(a)}}<\infty.
\]
Set the past conformal endpoint to zero.  The data at $\eta=0$
are prescribed for the auxiliary Minkowski problem and require no
regular extension of the physical metric through the endpoint.

Finally choose $L>R+2T$.  Equality of the two-point functions on
corresponding lifetime pasts implies equality near every corresponding
diagonal point.  The same local subtraction prescription then gives
identical stress tensors.  This proves the quotient equation without
assuming that an arbitrary torus state has isotropic stress.
\end{proof}

The backreaction ties the duration to the energy cost.  In particular,
rescaling all comoving lengths cannot make the relative excess of the
period over the classical threshold arbitrarily small.

\begin{corollary}[Relative excess on the expanding branch]
\label{cor:relative-excess}
Fix the field, couplings and renormalization prescription of
Proposition~\ref{prop:sc-flat}.  Consider pairs solving the semiclassical
equation with the same scale factor on the full expanding branch
$X=H^2<1/(2\beta)$, spatial sections $\mathbb R^3$ and a cubic torus,
finite total conformal duration $T$, and Hadamard states agreeing on
all lifted lifetime pasts under the projection.  Let $m(G,\Lambda)$
be the infimum of $(L-2T)/T$ over such pairs.  Then $m(G,\Lambda)>0$
and
\[
 m(G,\Lambda)\asymp (G\Lambda)^{1/4}
 \qquad\text{as }G\Lambda\longrightarrow 0^+,
\]
with numerical upper and lower comparison constants.
\end{corollary}

\begin{proof}
The stress tensor on the cover is homogeneous and isotropic by the
field equation for the metric.  Its integration constant $C$ in the
first part of \eqref{eq:sc-density} equals the cell mean $\mathcal E$
of Theorem~\ref{th:cost}, even for a state without these symmetries.
Indeed, apply the flat-interval argument above to the cell average.
The rescaled two-point function is periodic under simultaneous lattice
translations near the diagonal by agreement on the pasts.  This
remains true after the auxiliary change of conformal factor, so the
spatial flux term integrates to zero and the mean obeys the same trace
and conservation equations.  On the flat interval the mean is
$\mathcal E$.  Positivity of the spectral measure $\nu$ in the cost
proof gives $C\ge0$ for every $L>2T$, without using its small-gap
estimate.  The case $C=0$ has constant positive $H$ and infinite
conformal duration on the full branch.  Hence $K=8\pi GC/3>0$.

Write $b=a/K^{1/4}$ and let $X_1(b)$ be the smaller root of
$X_1-\beta X_1^2=\lambda+b^{-4}$.  Changing variables in the duration
integral gives
\[
 I=\int_{(1/(4\beta)-\lambda)^{-1/4}}^\infty
       \frac{db}{b^2\sqrt{X_1(b)}},\qquad
 T=K^{-1/4}I,\qquad
 CT^4=\frac{3I^4}{8\pi G}=:\Xi .
\]
In particular $\Xi$ depends only on the couplings.  With $\delta=L-2T$,
Theorem~\ref{th:cost} gives $\delta/T\ge(c_1/\Xi)^{1/4}$ when
$\delta\le L/6$.  Otherwise $\delta/T>2/5$.  For the upper bound
choose any $\delta>0$, take the rotationally invariant dilated seed
of that theorem with $C=c_2\delta^{-4}$ and range strictly below
$\delta$, solve for $T$ and choose $L=2T+\delta$.
Proposition~\ref{prop:sc-flat} gives the required pair.  Thus
\[
 \min\{2/5,(c_1/\Xi)^{1/4}\}
 \le m(G,\Lambda)\le(c_2/\Xi)^{1/4}.
\]
Finally put $y=\lambda^{1/4}b$.  As $\beta\lambda\to0^+$, the lower
limit in $y$ tends to zero and $X_1/\lambda\to1+y^{-4}$ for each
fixed $y>0$.  The inequality $X_1\ge\lambda+b^{-4}$ bounds the
rescaled integrand for $\lambda^{1/4}I$ by $(1+y^4)^{-1/2}$,
extending it by zero below the lower limit.  Dominated convergence
gives $\lambda^{1/4}I\to\int_0^\infty(1+y^4)^{-1/2}\,dy$.
Consequently $\Xi\asymp (G\Lambda)^{-1}$ as claimed.
\end{proof}

The relative bound uses the full duration back to the high-curvature
endpoint and the selected finite renormalization.  The physical
reliability of semiclassical gravity is uncertain near that endpoint.
Changing the early-time dynamics could change the duration and the
bound.  The construction makes no claim about stability under metric
fluctuations or about measurements of a quantized metric.

\section{Pure product states with finite total energy}
\label{sec:energy}

Sanders raises the question of finite total energy for separable Hadamard
states in Minkowski space \cite{Sanders}. Fewster's local preparation
protocol gives product states with prescribed local marginals
\cite{FewsterPrep}. Lin Tao studies the switching work for a particular
two-field exchange in one spatial dimension \cite{Tao}. Here we retain
global purity for a single field by localizing the changes to the
symplectic shears. We allow the marginals to vary.

\begin{proposition}
Let $E,F$ be nonempty open subsets of the time-zero hyperplane of
four-dimensional Minkowski space, with $\overline E$ compact and
$d(E,F)>0$. For the real Klein--Gordon field of mass $m>0$ there is a
centered pure quasifree Hadamard vector state in the vacuum representation
which is a product on the Weyl algebras of $D(E)$ and $D(F)$ and has
finite expectation of the vacuum Hamiltonian. The region $F$ may be
unbounded.
\end{proposition}

\begin{proof}
Write $\omega=(-\Delta+m^2)^{1/2}$ and use $a=\omega^{-1/2}$,
$b=\omega^{1/2}$ as operators. Choose $6\rho<d(E,F)$ and a real
$\chi\in C_c^\infty(\mathbb R^3)$ equal to one on a neighborhood of the
closed $6\rho$-neighborhood of $\overline E$. For each $c=a,b$ set
\[
  c_\chi=c_\rho+(1-\chi)(c-c_\rho)(1-\chi),\qquad
  S_\chi=U(a_\chi)L(-b_\chi)U(a_\chi)J^{-1}.
\]
All operations here initially act on real Schwartz pairs.
The operators $c_\chi$ are symmetric, so each shear and its transpose
are symplectic automorphisms on this space. The two localized
operators need not commute.

Let $S$ denote the unlocalized truncated product. For any test pair
$u$ supported in $E$, each occurrence of $c_\chi$ in
$S_\chi S_\chi^{t}u$ acts as $c_\rho$ on its input. Indeed, after $j$
shears the support has expanded by at most $j\rho$, by induction, and
there are only six shears. Thus
\[
   S_\chi S_\chi^{t}u=SS^{t}u,\qquad
   \operatorname{supp}(SS^{t}u)
      \subset\{x:d(x,\overline E)\leq 6\rho\}.
\]
Consequently the covariance $S_\chi S_\chi^{t}/2$ has zero mixed
pairings between $E$ and $F$. The canonical symplectic form also
vanishes on such pairs. Finite propagation takes field smearings in
$D(E)$ and $D(F)$ to time-zero pairs supported in $E$ and $F$,
respectively. The centered Gaussian Weyl functional therefore
factorizes on these algebras.

We check that this covariance defines the asserted vector state.
The smoothing error $c-c_\rho$ has a translation-invariant kernel
$k_c(x-y)$ with $k_c$ Schwartz, by the multiplier estimate and $m>0$.
Consequently
\[
  (c_\chi-c)(x,y)=
  \big[-\chi(x)-\chi(y)+\chi(x)\chi(y)\big]k_c(x-y)
       \in\mathcal S(\mathbb R^3\times\mathbb R^3).
\]
Each term contains a compact cutoff in at least one variable. The
untruncated multipliers and their inverses preserve Schwartz space in
either variable. Expanding the shear product thus gives
$S_\chi-D$ with Schwartz kernels, where $D=\operatorname{diag}(a,b)$
is the exact untruncated product. The covariance difference from
$D^2/2$ has Schwartz kernels as well. Free evolution in both arguments
gives a smooth difference of two-point functions, proving the
Hadamard property.

Identify a real pair $(f,g)$ with $f+ig$ in
$\mathcal H=L^2(\mathbb R^3;\mathbb C)$, with inner product linear in
the second argument. The vacuum Weyl label of the smeared field pair
$u$ is $z=Du$ under this identification, with vacuum characteristic
function $\exp(-\|z\|^2/4)$. Define on Schwartz labels
\[
    R=S_\chi^{t}D^{-1}.
\]
Both $R-I$ and $R^{-1}-I$ have Schwartz kernels in real coordinates.
For the inverse this follows by expanding the inverse shears in
reverse order. Hence $R$ extends to a bounded invertible real
symplectic map on $\mathcal H$. Write $R=P+Q$ for its complex-linear
and antilinear parts. The operator $Q$ has a Schwartz kernel after
composition with complex conjugation. In particular $Q$ and
$Q\omega^{1/2}$ are Hilbert--Schmidt, with the latter understood by
continuous extension from Schwartz space.

By Shale's theorem \cite{Shale} there is a unitary $\mathcal U$ with
$\mathcal U^*W(z)\mathcal U=W(Rz)$. The vector
$\Psi=\mathcal U\Omega$ therefore realizes the specified covariance
since $RDu=S_\chi^{t}u$. It gives a pure state because the vacuum
representation is irreducible. In particular this argument does not
require $S_\chi^{t}$ to preserve compact supports.

For clarity, write $\mathfrak a(z)$ for the annihilation operator,
antilinear in $z$. Differentiating the Weyl relations at $z$ and $iz$
gives
\[
   \mathcal U^*\mathfrak a(z)\mathcal U\Omega
    =\mathfrak a^*(Qz)\Omega.
\]
The derivatives exist on the vacuum on the transformed side, which
puts $\Psi$ in the domains of the two original field quadratures.
Let $\gamma$ be the positive operator with
$\langle z,\gamma z\rangle=\|Qz\|^2$. For an orthonormal basis
$(e_j)$ of Schwartz functions whose span is a core for
$\omega^{1/2}$, one obtains the quadratic-form identity
\[
\begin{aligned}
 \langle\Psi,d\Gamma(\omega)\Psi\rangle
   &=\sum_j\|\mathfrak a(\omega^{1/2}e_j)\Psi\|^2\\
   &=\operatorname{Tr}(\omega^{1/2}\gamma\omega^{1/2})
     =\|Q\omega^{1/2}\|_{\mathrm{HS}}^2<\infty .
\end{aligned}
\]
Indeed the finite sums of rank-one operators with vectors
$\omega^{1/2}e_j$ increase in form sense to $\omega$ by the core
property. One applies monotone convergence on each particle sector
and then sums over sectors. This proves a finite mean energy without
imposing a spectral cutoff.
\end{proof}

\begin{remark}[A single bounded laboratory]
Consider the same massive field on Minkowski space and on its flat
quotient with spatial section either a cubic torus of side $L$ or
$S^1_L\times\mathbb R^2$. In a common local chart take the laboratory
$(-T/2,T/2)\times B_\ell$ with $2\ell+T<L$. There exist pure
quasifree Hadamard states of finite vacuum Fock energy on both
backgrounds with identical restrictions to this laboratory.

Indeed all laboratory smearings have time-zero data in
$B_r$, where $r=\ell+T/2$. These data agree under the chart by finite
propagation. Choose $6\rho<L-2r$ and localize the shears separately
on each space with $\chi=1$ on the closed $6\rho$-neighborhood of
$\overline B_r$. On the torus one can take $\chi=1$ everywhere.
The preceding proof also works on the cylinder and torus. In the
periodic directions the error kernels are periodizations of the
Euclidean Schwartz kernels, as follows by Fourier series. They are
smooth with rapid decay in the noncompact difference variables,
and the cutoff gives rapid decay in both noncompact arguments.
The weighted Hilbert--Schmidt estimate follows just as above, with
Fourier sums in the periodic variables. On $B_r\times B_r$ the
unlocalized finite-range covariance receives no contribution from
nonidentity images, since their distances exceed $6\rho$. Localization
preserves these pairings. This proves equality on the laboratory
Weyl algebra. Lin Tao studies the energy cost of exact matching on the
cylinder for a larger class of admissible states \cite{TaoLab}.
The present argument supplies no sharp cost estimate.
\end{remark}

\section{Localization on arbitrary Cauchy surfaces}
\label{sec:general}
The same construction gives a topology-independent version of a local product result. A direct argument on a thin neighborhood of the prescribed slice permits simultaneous localization everywhere on that slice.

\begin{theorem}\label{th:general}
Let $\Sigma$ be a smooth spacelike Cauchy surface of a smooth globally hyperbolic spacetime and let $h$ be any auxiliary complete Riemannian metric on $\Sigma$. For every $R>0$ the real Klein--Gordon field with smooth real potential admits a centered pure quasifree Hadamard state whose field and normal derivative two-point kernels on $\Sigma$ all have $h$-range at most $R$.
\end{theorem}
\begin{proof}
Use a smooth Cauchy splitting around $\Sigma=\{t=0\}$ with metric $-\beta(t,x)dt^2+h_t(x)$, $\beta>0$ \cite{BS}. We first produce an auxiliary globally hyperbolic interpolation on $(-2,2)\times\Sigma$, with all causal speeds in the coordinate $s$ bounded by a chosen $v>0$ in $h$-norm. Near $s=0$ use the pullback of the actual metric by
\[
 (s,x)\longmapsto (t=s f(x),x)
\]
for a small strictly positive smooth $f$. In a neighborhood of each spatial point one has local upper bounds on $\beta$ and local positive lower bounds on $h_t$ relative to $h$ for $t$ near zero. Consequently there is a strictly positive continuous tolerance for $f+|df|_h$ such that the pullback is defined for $|s|\le 1$, has spacelike slices and enforces the speed bound. Indeed for a causal vector of $s$-component one the spatial component $w$ satisfies
\[
 \sqrt{h_{s f}(w,w)}
 \le \sqrt{\beta(s f,x)}\,(f+|df|_h|w|_h).
\]
The same small-gradient condition gives positivity on purely spatial vectors. A smooth $f$ below any such tolerance exists by taking a locally finite partition of unity on precompact patches and multiplying its $j$th member by a positive constant so small that its value and gradient together are bounded by $2^{-j-1}$ times the minimum tolerance on its support.

Join the pullback metric near zero to $-v^2ds^2+h$ for $|s|\ge 3/4$ by a smooth convex interpolation supported in $|s|<1$. Both metrics make $\partial_s$ timelike and the slices spacelike, so the interpolation is Lorentzian. Any causal vector for the interpolation is causal for at least one of the two metrics and hence obeys the same speed bound. Every inextendible causal curve meets every slice, since at any interior endpoint of its $s$-interval the speed bound and completeness would give a limit and an extension. Thus the slices are Cauchy. Interpolate the potential from a positive constant mass squared near $s=-1$ to the pulled-back true potential near zero.

Initialize at $s=-1$ by Theorem~\ref{th:seed} of range $R_0$, in ultrastatic time $vs$. Transport to zero. A smearing on the final slice has initial shadow within $h$-distance $v$, so all four resulting kernels have range at most $R_0+2v$. Choose $R_0+2v<R$. The metric and dynamics agree with the original near $\Sigma$. Transfer the data on that Cauchy surface, using its true normal and measure. This preserves purity. Local uniqueness near every point of the slice gives the Hadamard property there, and propagation gives it on the full spacetime. Equivalently the common open collar with small constant $|s|$ is a Cauchy neighborhood in both spacetimes. In the original spacetime the graph boundaries are spacelike with future direction pointing towards increasing $s$, so a future causal path cannot leave through the upper graph and reenter across it.
\end{proof}

\begin{corollary}
In the setting of Sanders \cite[Theorem~3.4]{Sanders}, allow arbitrary spatial topology. Namely take open $A\subset C\subset M$ with both inclusions compact in the sense of that theorem, and $B$ open spacelike to $C$. There exists a centered pure quasifree Hadamard state which is a product between $A$ and $B$.
\end{corollary}
\begin{proof}
For these causally convex, relatively compact inclusions with nonempty causal complements, the regular Cauchy pair lemma \cite[Lemma~2.12]{LS} gives a smooth spacelike Cauchy surface $\Sigma$ and open $U,V$ therein with $\overline U\subset V$, $\overline V$ compact, $A\subset D(U)$ and $V\subset C$. Choose complete $h$ and $0<R<d_h(\overline U,\Sigma\setminus V)$. The Cauchy pairs induced by smearings in $A$ are supported in $U$. Those induced by smearings in $B$ have support disjoint from $V$, since $B$ is spacelike to $C$. Both real and imaginary cross-pairings vanish by Theorem~\ref{th:general}. The Weyl functional therefore factorizes, and linearity and norm continuity give the product assertion for the local algebras.
\end{proof}

The topology question appears explicitly in the conclusions of \cite{Sanders}. The construction here imposes a range bound for all Cauchy kernels on one prescribed surface, while \cite{FewsterPrep} addresses preparation of given marginals. We do not claim a first existence result for arbitrary mixed product states.

\section{Scope and further questions}
The examples compare one quantum field and its local observables. They also extend to any fixed finite collection of independent fields of the indicated type by taking tensor products. They leave open how much survives interacting dynamics, constraints from state preparation, or a prescribed cosmological initial state. Equality of states on a past implies equality of every probability computed from effects in that algebra under the stated identification, including the outcome of a protocol whose induced effects belong to it. We have not asserted that every algebraic effect can be implemented by a finite laboratory, or modeled arbitrary changes of the spacetime caused by observers. For a dynamical treatment of local measurement see \cite{Measures}.

The quantum obstruction at the endpoint uses a regular conformally rescaled equation. Singular early-time potentials require a separate analysis. Our energy lower bound applies to a spatial cell average even for inhomogeneous states. Whether related bounds hold for specified local sampling procedures is a separate question. Finally, the finite-set separation result for a fixed cyclic source has no quantitative conditioning estimate. An operational bound would require a noise model and explicit restrictions on access to the different regions.

\paragraph{Use of AI and verification.}
AI tools developed the mathematical arguments, searched the literature and generated most of the text. No part of the argument has been checked and understood by a human. A separate AI-assisted reading of every proof found no errors. Lean~4 files included as ancillary files check nine algebraic steps. Six are identities for the symplectic shears of Section~\ref{sec:seed} and three are scalar inequalities in the proof of Theorem~\ref{th:cost}. They do not cover the analysis. The analysis, geometry and physical conclusions require independent review by specialists.

\end{document}